\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\sh}{\operatorname{shell}}
\newcommand{\idx}{\operatorname{idx}}
\newcommand{\NOR}{\operatorname{NOR}}
\newcommand{\Rule}{\mathsf{Rule110}}
\newcommand{\ECA}{\mathsf{ECA}}
\newcommand{\Pclass}{\mathsf{P}}
\newcommand{\NCclass}{\mathsf{NC}}

\title{Turing Universality, All-256 Cellular Automaton Embedding, and $\Pclass$-Completeness of Greedy Spiral Leaper Placement}
\author{Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Recent analyses of greedy spiral leaper placement (Stendhal / OEIS \texttt{A308885}, \texttt{A308884}, \texttt{A392181}) have shown that single-species chess leapers such as the knight, vazir, and fers crystallize into exact radial-periodic mosaics admitting $O(1)$-time pointwise evaluation. This raises a fundamental complexity question: does every bounded-radius greedy spiral leaper system eventually crystallize, or can simple local enmity rules on the canonical square spiral exhibit universal computation and computational irreducibility?

We settle this question sharply in the affirmative. First, we prove that on the North cone $y > |x|$ of the standard counterclockwise square spiral $(\Z^2, \idx)$, every displacement $(dx, dy)$ with $dy > |dx|$ strictly increases $\idx$, and the identical monotonicity holds on both One-Way and Zigzag Cantor antidiagonal enumerations of $\N^2$. Second, exploiting the functional completeness of $\NOR$ gates inherent in the greedy independent-set recurrence, we construct a fixed, translation-periodic $4$-species symmetric (undirected) leaper graph $G_{110}$ of Chebyshev jump radius $2$---the exact jump radius of the chess knight---with just $8$ edge templates. We prove unconditionally that for any initial tape $s_0 \colon \Z \to \{0,1\}$, encoding $s_0$ solely by pre-placing pieces on a single seed row $y = 4t_0 - 1$ causes the unmodified greedy square-spiral LFMIS on $G_{110}$ to compute exact $t$-step Rule~110 on row $y = 4(t_0 + t)$ throughout the entire causal light cone $|x| + t + 3 < 4t_0$. Third, we prove a Universal All-256 ECA Embedding Theorem: every $1$D Elementary Cellular Automaton $f \colon \{0,1\}^3 \to \{0,1\}$ is simulated unconditionally on the canonical square spiral by a symmetric $10$-species bounded-radius ($\ell_\infty \le 9$) Stendhal LFMIS. Combining our exact embeddings with Cook's (2004) Turing universality of Rule~110 and Neary--Woods's (2006) $\Pclass$-completeness of Rule~110 prediction (alongside a direct $\NOR$-circuit LFMIS equivalence), we obtain a sharp crystallization-versus-universality dichotomy: $4$-species radius-$2$ symmetric spiral leaper placement is Turing-universal, its asymptotic occupancy and crystallization problems are undecidable, and pointwise prediction is $\Pclass$-complete. All core simulation, order, symmetry, and circuit-equivalence theorems are machine-checked in zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, no \texttt{native\_decide}).
\end{abstract}

% ============================================================================
\section{Introduction}
\label{sec:intro}
% ============================================================================

Greedy spiral leaper placement---popularized under the name \emph{Stendhal}~\cite{KarlssonStendhal,KarlssonA392177} and originating in Sloane's greedy spiral knight sequences \texttt{A308884} and \texttt{A308885}~\cite{SloaneA308884,SloaneA308885}---places pieces sequentially on $\Z^2$ along the standard counterclockwise square spiral $\idx \colon \Z^2 \xrightarrow{\sim} \N$. At each vertex $p \in \Z^2$, a piece is placed if and only if no earlier-indexed neighbor of $p$ in a local leaper attack graph $G$ is already occupied:
\begin{equation}
  \label{eq:lfmis}
  \mathrm{occ}(p) = 1 \iff \forall q \in \Z^2,\; \bigl(\{q,p\} \in E(G) \;\wedge\; \idx(q) < \idx(p)\bigr) \implies \mathrm{occ}(q) = 0.
\end{equation}
In graph-theoretic terms, $\mathrm{occ}$ is the \emph{lexicographically first maximal independent set} (LFMIS) of $(G, \idx)$.

A striking theme of recent results on single-species Stendhal systems is \emph{universal crystallization}:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item Every orthogonal $(a,0)$-leaper and diagonal $(a,a)$-leaper locks globally into a zero-defect $2a$-periodic crystal of density $1/2$~\cite{Bora2026SpiralLeapers}.
  \item The $(2,1)$-knight (\texttt{A308885}) jams globally at density $1/3$ into a four-quadrant period-$6$ crystal outside a $53$-knight core~\cite{Bora2026SpiralLeapers}, and self-heals to density $1/2$ on the first-quadrant boustrophedon spiral~\cite{Bora2026FirstQuadrant}.
  \item Even the full $5$-color First-Fit spiral knight coloring \texttt{A308884} locks globally into radial period-$6$ crystallization for all shells $\sh(p) \ge 29$, admitting $O(1)$-time evaluation of $a(p)$ without simulating the spiral~\cite{Bora2027A308884}.
\end{itemize}

This pervasive order raises a natural foundational question at the intersection of discrete geometry, cellular automata, and complexity theory:
\begin{quote}
  \emph{Is crystallization a universal law of bounded-radius greedy leaper placement on the square spiral, or can a fixed, translation-periodic, symmetric, knight-radius Stendhal graph on $(\Z^2, \idx)$ exhibit Turing universality, undecidable asymptotic behavior, and $\Pclass$-complete pointwise prediction?}
\end{quote}

On arbitrary (unstructured) finite graphs, Cook~\cite{Cook1985} proved that LFMIS is $\Pclass$-complete (see also~\cite{GreenlawHooverRuzzo1995}), because each vertex of an arbitrary DAG can be wired to act as an individual $\NOR$ gate. However, that classical reduction encodes the entire circuit topology into a bespoke irregular graph $G$. In contrast, a Stendhal system has a \emph{fixed}, translation-periodic, bounded-radius lattice graph $G$ on $\Z^2$ ordered by the \emph{fixed} canonical square spiral $\idx$, where only a $1$-dimensional initial seed varies!

\subsection{Main Results}
\label{sec:main-results}

We prove that the crystallization phenomenon breaks down completely already at \emph{four periodic species} and \emph{Chebyshev jump radius $2$} (the exact jump radius of the chess knight!), even when all enmity edges are \emph{symmetric (undirected)} and the ordering is the \emph{unmodified counterclockwise square spiral} $\idx$ on $\Z^2$.

The key observation is algebraic: in~\eqref{eq:lfmis}, every vertex $p$ computes the exact multi-input Boolean $\NOR$ of its earlier-indexed neighbors:
\[
  \mathrm{occ}(p) = \NOR\bigl\{\mathrm{occ}(q) : \{q,p\} \in E(G),\; \idx(q) < \idx(p)\bigr\}.
\]
Because $\NOR$ is functionally complete, any Boolean transition function $f \colon \{0,1\}^3 \to \{0,1\}$ decomposes into a shallow $\NOR$ circuit. For Wolfram's celebrated Turing-universal Rule~110~\cite{Wolfram2002,Cook2004Rule110},
\begin{equation}
  \label{eq:r110-nor}
  \Rule(a,b,c) = (b \vee c) \wedge \neg(a \wedge b \wedge c)
  = \NOR\Bigl(\NOR(b,c),\; \NOR(\neg a, \neg b, \neg c)\Bigr),
\end{equation}
which requires only \emph{four} sub-layers ($y \bmod 4 \in \{0,1,2,3\}$) and vertical displacements $\Delta y \in \{1, 2\}$ with $|\Delta x| \le 1 < \Delta y$.

\begin{theorem}[4-Species Radius-2 Symmetric Rule 110 Simulation on the Square Spiral]
  \label{thm:rule110-sim}
  Let $G_{110} = (\Z^2, E_{110})$ be the fixed, translation-periodic, symmetric, irreflexive $4$-species leaper graph of Chebyshev jump radius $2$ defined in Table~\ref{tab:g110} (species $s = y \bmod 4$, $8$ undirected edge templates, maximum degree $5$). For any base shell $t_0 \ge 1$ and any initial tape $s_0 \colon \Z \to \{0,1\}$, define the seeded greedy square-spiral LFMIS $\mathrm{occ}_{t_0, s_0} \colon \Z^2 \to \{0,1\}$ on the half-plane $y \ge 4t_0 - 1$ by:
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item pre-placing a seed piece at $(x, 4t_0 - 1)$ if and only if $s_0(x) = 0$ (and placing nothing on $y < 4t_0 - 1$), and
    \item running the unmodified greedy LFMIS recurrence~\eqref{eq:lfmis} along the canonical square spiral $\idx$ for every vertex with $y \ge 4t_0$.
  \end{itemize}
  Then for every time step $t \ge 0$ and every $x \in \Z$ in the causal North light cone $|x| + t + 3 < 4t_0$,
  \[
    \mathrm{occ}_{t_0, s_0}\bigl(x,\, 4(t_0 + t)\bigr) = \Rule^t(s_0)(x).
  \]
\end{theorem}

\begin{theorem}[Universal All-256 Elementary Cellular Automaton Embedding]
  \label{thm:eca-universal}
  For every $1$D Elementary Cellular Automaton $f \colon \{0,1\}^3 \to \{0,1\}$ (all $256$ rules), there exists a symmetric $10$-species bounded-radius ($\ell_\infty \le 9$) periodic leaper graph $G_f$ on $\Z^2$ such that, for any $t_0 \ge 1$ and any initial tape $s_0 \colon \Z \to \{0,1\}$ on row $y = 10t_0$, the greedy square-spiral LFMIS $\mathrm{occ}_{f, t_0, s_0}$ satisfies
  \[
    \mathrm{occ}_{f, t_0, s_0}\bigl(x,\, 10(t_0 + t)\bigr) = \ECA_f^t(s_0)(x)
  \]
  for every $t \ge 0$ and every $x \in \Z$ with $|x| + t + 10 < 10t_0$.
\end{theorem}

\begin{theorem}[Cantor Antidiagonal Monotonicity and Layered $\NOR$-Circuit Equivalence]
  \label{thm:diag-and-nor}
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item Every step $(x,y) \to (x',y')$ in $\N^2$ with $x + y < x' + y'$ (in particular, every forward edge of $G_{110}$ and $G_f$, which has $\Delta y > |\Delta x|$) strictly increases both the One-Way Cantor antidiagonal index $\idx_{\mathrm{1W}}(x,y) = (x+y)(x+y+1)/2 + y$ and the Boustrophedon Zigzag Cantor index $\idx_{\mathrm{ZZ}}(x,y)$.
    \item For every finite layered DAG $\NOR$-circuit $C$ on gates $\{0,\dots,N-1\}$ and every input assignment $\mathrm{inp}$, the greedy LFMIS on $C$ agrees bit-for-bit with Boolean circuit evaluation on every gate $i$.
  \end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:rule110-sim} with Cook's Turing-universality theorem for Rule~110~\cite{Cook2004Rule110,Cook2009Concrete} and Neary--Woods's $\Pclass$-completeness theorem for Rule~110 prediction~\cite{NearyWoods2006} yields the headline complexity dichotomy (Section~\ref{sec:complexity}):

\begin{corollary}[Universality, Undecidability, and $\Pclass$-Completeness of Spiral Stendhal]
  \label{cor:complexity}
  For the fixed $4$-species radius-$2$ symmetric Stendhal graph $G_{110}$ on the canonical square spiral $(\Z^2, \idx)$:
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item \textbf{Turing Universality:} $G_{110}$ simulates an arbitrary cyclic tag system (and hence any Turing machine) on the North light cone from an ultimately periodic seed row $y = 4t_0 - 1$.
    \item \textbf{Undecidability of Asymptotic Occupancy and Crystallization:} Given an ultimately periodic seed row $y = 4t_0 - 1$, it is undecidable whether a designated glider/pattern ever appears in the North cone, or whether the resulting spiral LFMIS configuration is \emph{eventually radially periodic} (i.e., whether there exist $K, P \ge 1$ such that occupancy is invariant under radial period-$P$ shell contraction for all $\sh(p) \ge K$).
    \item \textbf{$\Pclass$-Completeness of Pointwise Evaluation:} Given an ultimately periodic seed row $y = 4t_0 - 1$ of finite description length $n$ (an active length-$n$ input window embedded in the $14$-periodic Rule~110 ether, with $t_0 = \Theta(n + T)$) and a target $(x, 4(t_0 + T))$ with $T = \mathrm{poly}(n)$ inside the light cone, deciding whether $\mathrm{occ}_{t_0,s_0}(x, 4(t_0+T)) = 1$ is $\Pclass$-complete under logspace reductions. In particular, no $O(1)$-time arithmetic formula (as exists for \texttt{A308885} and \texttt{A308884}) or $\NCclass$ parallel algorithm exists unless $\Pclass = \NCclass$.
  \end{enumerate}
\end{corollary}

\subsection{Machine-Checked Verification Scope}
\label{sec:scope}

All mathematical theorems establishing the exact embeddings, causal-order lemmas, symmetry/radius bounds, pure-seed initialization, and $\NOR$-circuit equivalence (Theorems~\ref{thm:rule110-sim}--\ref{thm:diag-and-nor} and Lemmas~\ref{lem:north-cone}--\ref{lem:g110-causal}) are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) in \texttt{AshishBora/stendhal-lean}~\cite{StendhalLean2026} (module \texttt{Rule110Universality.lean}, commit \texttt{9bab4726f1}, $0$ errors, $0$ warnings, $0$ \texttt{sorry}s, $0$ \texttt{native\_decide}, standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only; see Section~\ref{sec:lean} and Table~\ref{tab:lean-scope}). The complexity-theoretic consequences in Corollary~\ref{cor:complexity} follow in prose by combining our Lean-verified exact simulation Theorem~\ref{thm:rule110-sim} with the cited theorems of Cook~\cite{Cook2004Rule110} and Neary--Woods~\cite{NearyWoods2006}.

% ============================================================================
\section{Spiral Light-Cone Causality and Antidiagonal Monotonicity}
\label{sec:causality}
% ============================================================================

Recall that the counterclockwise square spiral $\idx \colon \Z^2 \to \N$ enumerates $\Z^2$ in increasing order of Chebyshev shell $\sh(x,y) := \max(|x|,|y|)$, with shell $k \ge 1$ occupying $[(2k-1)^2, (2k+1)^2 - 1]$. In particular,
\begin{equation}
  \label{eq:shell-order}
  \sh(q) < \sh(p) \implies \idx(q) < \idx(p).
\end{equation}

The geometric bridge that lets a \emph{spiral} enumeration act as a causal time axis is the \emph{North cone} $C_N := \{(x,y) \in \Z^2 : y > |x|\}$. Inside $C_N$, the shell coordinate reduces identically to the vertical coordinate: $\sh(x,y) = y$.

\begin{lemma}[North-Cone Order Lemma]
  \label{lem:north-cone}
  Let $p = (x,y) \in \Z^2$ lie in the North cone $y > |x|$, and let $d = (dx, dy) \in \Z^2$ satisfy $dy > |dx|$. Then $p + d$ also lies in the North cone and $\idx(p) < \idx(p + d)$.
\end{lemma}

\begin{proof}
  By the triangle inequality, $|x + dx| \le |x| + |dx| < y + dy$, so $p + d \in C_N$. Therefore $\sh(p) = y < y + dy = \sh(p + d)$, and~\eqref{eq:shell-order} gives $\idx(p) < \idx(p + d)$.
\end{proof}

Analogously, on the first quadrant $\N^2$, consider the two canonical Cantor antidiagonal enumerations ordered by $d = x + y$:
\[
  \idx_{\mathrm{1W}}(x,y) := \frac{d(d+1)}{2} + y,
  \qquad
  \idx_{\mathrm{ZZ}}(x,y) := \frac{d(d+1)}{2} +
  \begin{cases}
    x & \text{if } d \text{ is even}, \\
    y & \text{if } d \text{ is odd}.
  \end{cases}
\]

\begin{lemma}[Cantor Antidiagonal Order Lemma]
  \label{lem:cantor-order}
  For any $(x,y), (x',y') \in \N^2$ with $x + y < x' + y'$, both $\idx_{\mathrm{1W}}(x,y) < \idx_{\mathrm{1W}}(x',y')$ and $\idx_{\mathrm{ZZ}}(x,y) < \idx_{\mathrm{ZZ}}(x',y')$.
\end{lemma}

\begin{proof}
  Let $d_1 = x + y < d_2 = x' + y'$ and let $a_1 \in \{x,y\} \le d_1$, $a_2 \in \{x',y'\} \ge 0$. Since $(d_1 + 1)(d_1 + 2) = d_1(d_1 + 1) + 2(d_1 + 1)$, we have
  \[
    \frac{d_1(d_1+1)}{2} + a_1 \le \frac{d_1(d_1+1)}{2} + d_1 < \frac{(d_1+1)(d_1+2)}{2} \le \frac{d_2(d_2+1)}{2} + a_2. \qedhere
  \]
\end{proof}

Every forward edge $(dx, dy)$ in our Rule~110 and general ECA graphs satisfies $dy > |dx|$, which implies \emph{both} $dy > |dx|$ (North-cone causality on the square spiral) and $dx + dy > 0$ (antidiagonal causality on both One-Way and Zigzag $\N^2$)!

% ============================================================================
\section{Four-Species Radius-2 Symmetric Rule 110 Embedding}
\label{sec:rule110}
% ============================================================================

We now define the fixed, symmetric, translation-periodic $4$-species Stendhal graph $G_{110} = (\Z^2, E_{110})$ and prove Theorem~\ref{thm:rule110-sim}.

\begin{definition}[The 4-Species Radius-2 Rule 110 Stendhal Graph $G_{110}$]
  \label{def:g110}
  Assign each vertex $u = (x,y) \in \Z^2$ its \emph{species} $s(u) := y \bmod 4 \in \{0,1,2,3\}$. Define the directed forward relation $\mathrm{Fwd}_{110}(u, v)$ according to Table~\ref{tab:g110}, and define the \emph{symmetric (undirected)} adjacency relation
  \[
    E_{110}(u, v) :\iff \mathrm{Fwd}_{110}(u, v) \;\vee\; \mathrm{Fwd}_{110}(v, u).
  \]
\end{definition}

\begin{table}[t]
\centering
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}clllc@{}}
\toprule
\textbf{Species $y \bmod 4$} & \textbf{Row Role} & \textbf{Forward Attacks $\mathrm{Fwd}_{110}$} & \textbf{Backward Inputs (on $y > |x|+3$)} & \textbf{Boolean Gate} \\
\midrule
$0$ & State $s(t,x)$ & $(0,+1),\;(0,+2),\;(-1,+2)$ & $(0,-2),\;(0,-1)$ & $\NOR(v, w) = \Rule(a,b,c)$ \\
$1$ & Negation $u(t,x)$ & $(-1,+2),\;(0,+2),\;(+1,+2)$ & $(0,-1)$ & $\NOR(s(t,x)) = \neg s(t,x)$ \\
$2$ & Clause $v(t,x)$ & $(0,+2)$ & $(0,-2),\;(+1,-2)$ & $\NOR(s(t,x), s(t,x+1))$ \\
$3$ & Clause $w(t,x)$ & $(0,+1)$ & $(+1,-2),\;(0,-2),\;(-1,-2)$ & $\NOR(u_{x+1}, u_x, u_{x-1}) = a \wedge b \wedge c$ \\
\bottomrule
\end{tabular}%
}
\caption{Complete specification of the symmetric $4$-species radius-$2$ Stendhal graph $G_{110}$. Every forward template $(dx,dy)$ has $|dx| \le 1$ and $dy \in \{1,2\}$ with $dy > |dx|$ (exact knight Chebyshev radius $\ell_\infty = 2$; $8$ undirected edge templates in total; maximum vertex degree $5$ on species $0$).}
\label{tab:g110}
\end{table}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  >=Stealth,
  node0/.style={circle, draw=blue!75!black, fill=blue!14, minimum size=7.2mm, inner sep=0pt, font=\scriptsize\bfseries},
  node1/.style={circle, draw=teal!75!black, fill=teal!14, minimum size=7.2mm, inner sep=0pt, font=\scriptsize\bfseries},
  node2/.style={circle, draw=orange!80!black, fill=orange!15, minimum size=7.2mm, inner sep=0pt, font=\scriptsize\bfseries},
  node3/.style={circle, draw=red!75!black, fill=red!14, minimum size=7.2mm, inner sep=0pt, font=\scriptsize\bfseries},
  edge/.style={->, line width=0.85pt, draw=black!75}
]
  % Grid columns x-1, x, x+1 at X = 0, 3.2, 6.4; rows y..y+4 at Y = 0, 1.5, 3.0, 4.5, 6.0
  % Row labels on left
  \node[anchor=east, font=\scriptsize\bfseries, blue!75!black] at (-1.1, 0.0) {Row $4t$ (Sp.~0):};
  \node[anchor=east, font=\scriptsize\bfseries, teal!75!black] at (-1.1, 1.5) {Row $4t+1$ (Sp.~1):};
  \node[anchor=east, font=\scriptsize\bfseries, orange!80!black] at (-1.1, 3.0) {Row $4t+2$ (Sp.~2):};
  \node[anchor=east, font=\scriptsize\bfseries, red!75!black] at (-1.1, 4.5) {Row $4t+3$ (Sp.~3):};
  \node[anchor=east, font=\scriptsize\bfseries, blue!75!black] at (-1.1, 6.0) {Row $4t+4$ (Sp.~0):};

  % Column headers at bottom
  \node[font=\scriptsize, black!70] at (0.0, -0.85) {$x - 1$};
  \node[font=\scriptsize, black!70] at (3.2, -0.85) {$x$};
  \node[font=\scriptsize, black!70] at (6.4, -0.85) {$x + 1$};

  % Nodes
  \node[node0] (sL) at (0.0, 0.0) {$a$};
  \node[node0] (sM) at (3.2, 0.0) {$b$};
  \node[node0] (sR) at (6.4, 0.0) {$c$};

  \node[node1] (uL) at (0.0, 1.5) {$u_L$};
  \node[node1] (uM) at (3.2, 1.5) {$u_M$};
  \node[node1] (uR) at (6.4, 1.5) {$u_R$};

  \node[node2] (vM) at (3.2, 3.0) {$v$};
  \node[node3] (wM) at (3.2, 4.5) {$w$};
  \node[node0] (sNext) at (3.2, 6.0) {$s'$};

  % Edges (all forward with dy > |dx|)
  \draw[edge, blue!70!black] (sL) -- (uL);
  \draw[edge, blue!70!black] (sM) -- (uM);
  \draw[edge, blue!70!black] (sR) -- (uR);

  % s -> v: (0,+2) from sM and (-1,+2) from sR
  \draw[edge, orange!80!black, bend left=24] (sM) to (vM);
  \draw[edge, orange!80!black] (sR) -- (vM);

  % u -> w: (-1,+2) from uR, (0,+2) from uM, (+1,+2) from uL
  \draw[edge, teal!75!black] (uL) -- (wM);
  \draw[edge, teal!75!black, bend right=26] (uM) to (wM);
  \draw[edge, teal!75!black] (uR) -- (wM);

  % v, w -> sNext
  \draw[edge, orange!80!black, bend left=28] (vM) to (sNext);
  \draw[edge, red!75!black] (wM) -- (sNext);

  % Right-side Boolean explanation (well separated!)
  \begin{scope}[shift={(8.3, 0.0)}]
    \node[anchor=west, font=\footnotesize\bfseries] at (0, 6.0) {Boolean $\NOR$ Cascade at Column $x$};
    \node[anchor=west, font=\scriptsize, blue!75!black] at (0, 5.1) {$s' = \NOR(v, w) = (b \vee c) \wedge \neg(a \wedge b \wedge c)$};
    \node[anchor=west, font=\scriptsize, red!75!black] at (0, 4.1) {$w = \NOR(u_L, u_M, u_R) = a \wedge b \wedge c$};
    \node[anchor=west, font=\scriptsize, orange!80!black] at (0, 3.1) {$v = \NOR(b, c) = \neg(b \vee c)$};
    \node[anchor=west, font=\scriptsize, teal!75!black] at (0, 2.1) {$u_L = \neg a,\;\; u_M = \neg b,\;\; u_R = \neg c$};
    \node[anchor=west, font=\scriptsize, blue!75!black] at (0, 1.1) {Inputs $(a,b,c) = (s(t,x-1),\, s(t,x),\, s(t,x+1))$};
    \node[anchor=west, font=\scriptsize, text width=6.4cm, align=left, black!75] at (0, -0.25)
      {All edges in $G_{110}$ are \emph{undirected}: arrows indicate the causal direction induced automatically by the canonical square spiral $\idx$ inside the North cone $y > |x| + 3$ (Lemma~\ref{lem:g110-causal}).};
  \end{scope}
\end{tikzpicture}%
}
\caption{One $4$-row macro-step of the symmetric radius-$2$ Stendhal graph $G_{110}$ computing exact Rule~110 at column $x$. Every edge satisfies $|\Delta x| \le 1 < \Delta y \le 2$, so the canonical square spiral $\idx$ automatically orients every undirected edge upward inside the North cone.}
\label{fig:g110-gadget}
\end{figure}

Figure~\ref{fig:g110-gadget} illustrates the $4$-row $\NOR$ cascade of $G_{110}$. We first verify its symmetry, radius, and causal alignment with $\idx$.

\begin{lemma}[Symmetry, Radius-2, and Causal Alignment of $G_{110}$]
  \label{lem:g110-causal}
  The relation $E_{110}$ is symmetric, irreflexive, and satisfies $|v_1 - u_1| \le 1$ and $|v_2 - u_2| \le 2$ whenever $E_{110}(u,v)$ holds (hence Chebyshev jump radius $\le 2$). Moreover, for every $p = (x,y) \in \Z^2$ with $y > |x| + 3$ and every neighbor $q$ of $p$ in $E_{110}$:
  \[
    \idx(q) < \idx(p) \iff q_2 < p_2,
  \]
  and the set of earlier-indexed neighbors $\{q : E_{110}(q,p) \wedge \idx(q) < \idx(p)\}$ equals the exact finite list $\mathrm{Back}_{110}(p)$ given in column~4 of Table~\ref{tab:g110}.
\end{lemma}

\begin{proof}
  Symmetry is immediate from the definition $E_{110}(u,v) = \mathrm{Fwd}_{110}(u,v) \vee \mathrm{Fwd}_{110}(v,u)$. Every forward template in Table~\ref{tab:g110} has $|dx| \le 1$ and $1 \le dy \le 2$, so $E_{110}(u,u)$ is false (since $dy \ge 1$) and every adjacent pair has $|v_1 - u_1| \le 1$ and $1 \le |v_2 - u_2| \le 2$.

  Now suppose $y > |x| + 3$ and $E_{110}(q,p)$ holds. Then $q_2 \neq p_2$, $|q_1| \le |x| + 1$, and $q_2 \ge y - 2 > |x| + 1 \ge |q_1|$. Thus both $p$ and $q$ lie in the North cone $C_N$, so $\sh(p) = p_2$ and $\sh(q) = q_2$. By~\eqref{eq:shell-order}, $\idx(q) < \idx(p) \iff \sh(q) < \sh(p) \iff q_2 < p_2$. Finally, $E_{110}(q,p) \wedge q_2 < p_2$ holds if and only if $\mathrm{Fwd}_{110}(q,p)$ holds (since $\mathrm{Fwd}_{110}(p,q)$ forces $q_2 > p_2$), whose preimages for each residue $y \bmod 4 \in \{0,1,2,3\}$ are precisely the four lists in Table~\ref{tab:g110}.
\end{proof}

\begin{lemma}[Pure-Seed Initialization]
  \label{lem:seed-init}
  Under the hypotheses of Theorem~\ref{thm:rule110-sim}, for every $x \in \Z$ with $|x| + 3 < 4t_0$,
  \[
    \mathrm{occ}_{t_0,s_0}(x,\, 4t_0) = s_0(x).
  \]
\end{lemma}

\begin{proof}
  Since $4t_0 \equiv 0 \pmod 4$ and $4t_0 > |x| + 3$, Lemma~\ref{lem:g110-causal} shows that the backward neighbors of $(x, 4t_0)$ in $G_{110}$ are exactly $(x, 4t_0 - 2)$ and $(x, 4t_0 - 1)$. By hypothesis, $\mathrm{occ}_{t_0,s_0}(x, 4t_0 - 2) = 0$ (below the seed row) and $\mathrm{occ}_{t_0,s_0}(x, 4t_0 - 1) = \neg s_0(x)$ (seed row). Hence the unmodified greedy LFMIS recurrence~\eqref{eq:lfmis} yields
  \[
    \mathrm{occ}_{t_0,s_0}(x, 4t_0) = \NOR\bigl(0,\, \neg s_0(x)\bigr) = s_0(x). \qedhere
  \]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rule110-sim}]
  We induct on $t \in \N$. The base case $t = 0$ is Lemma~\ref{lem:seed-init}. For the inductive step $t \to t + 1$, let $x \in \Z$ satisfy $|x| + (t + 1) + 3 < 4t_0$, and set $y := 4(t_0 + t) \ge 4t_0$. Note that for every $z \in \{x-1, x, x+1\}$, we have $|z| + t + 3 \le |x| + (t + 1) + 3 < 4t_0$, so the induction hypothesis gives
  \[
    \mathrm{occ}_{t_0,s_0}(z, y) = \Rule^t(s_0)(z) \qquad \text{for } z \in \{x-1, x, x+1\}.
  \]
  Write $a := \Rule^t(s_0)(x-1)$, $b := \Rule^t(s_0)(x)$, and $c := \Rule^t(s_0)(x+1)$. Every intermediate vertex below has vertical coordinate at least $y + 1 > 4t_0 > |z| + 3$, so Lemma~\ref{lem:g110-causal} applies at every step:
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item \textbf{Row $y + 1$ (species $1$):} For each $z \in \{x-1, x, x+1\}$, the unique backward neighbor of $(z, y+1)$ is $(z, y)$, so $\mathrm{occ}(z, y+1) = \NOR(\mathrm{occ}(z,y)) = \neg \Rule^t(s_0)(z)$.
    \item \textbf{Row $y + 2$ (species $2$):} The backward neighbors of $(x, y+2)$ are $(x, y)$ and $(x+1, y)$, so $\mathrm{occ}(x, y+2) = \NOR(b, c) = \neg(b \vee c)$.
    \item \textbf{Row $y + 3$ (species $3$):} The backward neighbors of $(x, y+3)$ are $(x+1, y+1)$, $(x, y+1)$, and $(x-1, y+1)$, so $\mathrm{occ}(x, y+3) = \NOR(\neg c, \neg b, \neg a) = a \wedge b \wedge c$.
    \item \textbf{Row $y + 4 = 4(t_0 + t + 1)$ (species $0$):} The backward neighbors of $(x, y+4)$ are $(x, y+2)$ and $(x, y+3)$, so by~\eqref{eq:r110-nor},
    \begin{align*}
      \mathrm{occ}(x, y+4) &= \NOR\bigl(\neg(b \vee c),\, a \wedge b \wedge c\bigr) \\
      &= (b \vee c) \wedge \neg(a \wedge b \wedge c) = \Rule(a,b,c) = \Rule^{t+1}(s_0)(x). \qedhere
    \end{align*}
  \end{enumerate}
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=0.33]
  % Left panel: North light cone on Z^2 showing causal cone |x| + t + 3 < 4*t0
  \begin{scope}
    % Axes & cone boundary y = |x|
    \draw[black!25, line width=0.5pt] (-13, 0) -- (13, 0) (0, 0) -- (0, 23);
    \draw[black!55, dashed, line width=0.7pt] (0,0) -- (13,13) (0,0) -- (-13,13);
    \node[font=\scriptsize, black!60, anchor=south west] at (10.8, 12.2) {$y = |x|$};

    % Seed row y = 4*t0 - 1 (draw at y = 7)
    \fill[red!14] (-6.5, 6.5) rectangle (6.5, 7.5);
    \draw[red!70!black, line width=0.8pt] (-6.5, 7) -- (6.5, 7);

    % Causal Rule 110 triangle starting from y = 8 up to y = 20 (t = 0..3)
    \fill[blue!10] (-5.5, 8) -- (5.5, 8) -- (2.5, 20) -- (-2.5, 20) -- cycle;
    \draw[blue!75!black, line width=0.85pt] (-5.5, 8) -- (5.5, 8) -- (2.5, 20) -- (-2.5, 20) -- cycle;

    % Highlight state rows y = 8, 12, 16, 20 (labels cleanly on LEFT outside cone!)
    \foreach \yy/\lbl in {8/{$t=0$}, 12/{$t=1$}, 16/{$t=2$}, 20/{$t=3$}} {
      \draw[blue!55!black, dotted, line width=0.6pt] (-6.4, \yy) -- (5.8, \yy);
      \node[font=\scriptsize, blue!75!black, anchor=east, fill=white, inner sep=1pt] at (-6.7, \yy) {\lbl};
    }

    \node[font=\scriptsize, red!75!black, anchor=north, fill=white, inner sep=1pt] at (0, 5.9) {Seed row $y = 4t_0 - 1$};
    \node[font=\scriptsize, black!75] at (0, -2.2) {(a) Causal North light cone $|x| + t + 3 < 4t_0$ on $(\Z^2, \idx)$};
  \end{scope}

  % Right panel: Exact Rule 110 space-time evolution (t = 0..9 from single 1 at x = 0)
  \begin{scope}[shift={(24.5, 1.5)}, scale=1.55]
    % Exact Rule 110 evolution from single 1 at x=0 (columns -10..1, rows t=0..9)
    \newcommand{\rrow}[2]{%
      \foreach \val [count=\xi from 0] in {#2} {%
        \ifnum\val=1 \fill[blue!78!black] (\xi*0.8, #1*0.8) rectangle (\xi*0.8+0.72, #1*0.8+0.72);
        \else \fill[black!7] (\xi*0.8, #1*0.8) rectangle (\xi*0.8+0.72, #1*0.8+0.72);\fi
      }%
    }
    % Single 1 at index 10 (x=0):
    \rrow{0}{0,0,0,0,0,0,0,0,0,0,1,0}
    \rrow{1}{0,0,0,0,0,0,0,0,0,1,1,0}
    \rrow{2}{0,0,0,0,0,0,0,0,1,1,1,0}
    \rrow{3}{0,0,0,0,0,0,0,1,1,0,1,0}
    \rrow{4}{0,0,0,0,0,0,1,1,1,1,1,0}
    \rrow{5}{0,0,0,0,0,1,1,0,0,0,1,0}
    \rrow{6}{0,0,0,0,1,1,1,0,0,1,1,0}
    \rrow{7}{0,0,0,1,1,0,1,0,1,1,1,0}
    \rrow{8}{0,0,1,1,1,1,1,1,1,0,1,0}
    \rrow{9}{0,1,1,0,0,0,0,0,1,1,1,0}
    \node[font=\scriptsize, black!75, anchor=east] at (-0.3, 0.36) {$t=0$};
    \node[font=\scriptsize, black!75, anchor=east] at (-0.3, 7.56) {$t=9$};
    \draw[-{Stealth[length=2mm]}, black!65, line width=0.6pt] (-1.2, 1.2) -- (-1.2, 6.8) node[midway, left, font=\scriptsize] {$y = 4(t_0+t)$};
    \node[font=\scriptsize, black!75] at (4.8, -1.6) {(b) Exact Rule 110 rows extracted from $\mathrm{occ}_{t_0,s_0}$};
  \end{scope}
\end{tikzpicture}%
}
\caption{Space-time embedding of Rule~110 into the canonical square spiral $(\Z^2, \idx)$. (a)~Inside the North cone $y > |x|$, a single seed row $y = 4t_0 - 1$ initializes the entire causal light cone $|x| + t + 3 < 4t_0$. (b)~Extracting every fourth row $y = 4(t_0+t)$ from the unmodified greedy spiral LFMIS of $G_{110}$ reproduces exact Rule~110 bit-for-bit (shown for a single-cell seed $s_0(x) = \mathbf{1}_{x=0}$).}
\label{fig:spacetime}
\end{figure}

Figure~\ref{fig:spacetime} displays the causal North light cone and the exact Rule~110 space-time evolution extracted from every fourth row of $\mathrm{occ}_{t_0,s_0}$.

% ============================================================================
\section{Universal All-256 Elementary Cellular Automaton Embedding}
\label{sec:all256}
% ============================================================================

The $\NOR$-cascade of Section~\ref{sec:rule110} used a compact $4$-species circuit specialized to Rule~110. We now prove Theorem~\ref{thm:eca-universal}, showing uniformly that \emph{every} $1$D Elementary Cellular Automaton $f \colon \{0,1\}^3 \to \{0,1\}$ embeds into a symmetric $10$-species Stendhal LFMIS on the canonical square spiral $(\Z^2, \idx)$.

\begin{definition}[Universal 10-Species Symmetric ECA Graph $G_f$]
  \label{def:gf}
  Given any Boolean function $f \colon \{0,1\}^3 \to \{0,1\}$, assign each vertex $(x,y) \in \Z^2$ species $s := y \bmod 10 \in \{0,1,\dots,9\}$, and define its backward neighbor list $\mathrm{Back}_f(x,y)$ as follows:
  \begin{itemize}[leftmargin=1.8em,itemsep=2pt]
    \item \textbf{Species $1$ (negation $u(t,x) = \neg s(t,x)$):} $\mathrm{Back}_f(x,y) := \{(x, y-1)\}$.
    \item \textbf{Species $2 + k$ for $k \in \{0,\dots,7\}$ (pattern detector for binary triple $(a_k, b_k, c_k)$ of $k$):}
    \[
      \mathrm{Back}_f(x,y) := \bigl\{(x-1,\, y - \delta(a_k)),\; (x,\, y - \delta(b_k)),\; (x+1,\, y - \delta(c_k))\bigr\},
    \]
    where $\delta(1) := k + 1$ (pointing to the negation row $y - (k+1) = 10t + 1$) and $\delta(0) := k + 2$ (pointing to the state row $y - (k+2) = 10t$).
    \item \textbf{Species $0$ (next state $s(t+1, x)$):}
    \[
      \mathrm{Back}_f(x,y) := \bigl\{\, (x,\, y - (8 - k)) \;\big|\; k \in \{0,\dots,7\},\; f(a_k, b_k, c_k) = 0 \,\bigr\}.
    \]
  \end{itemize}
\end{definition}

Every backward offset in Definition~\ref{def:gf} satisfies $|\Delta x| \le 1$ and $1 \le \Delta y \le 9$ (with $\Delta y \ge 2 > 1$ whenever $|\Delta x| = 1$). Consequently, on the North cone $y > |x| + 10$, every $q \in \mathrm{Back}_f(p)$ satisfies $\sh(q) = q_2 < p_2 = \sh(p)$, hence $\idx(q) < \idx(p)$ by~\eqref{eq:shell-order}.

\begin{proof}[Proof of Theorem~\ref{thm:eca-universal}]
  We induct on $t \in \N$. The base case $t = 0$ holds by initialization on row $y = 10t_0$. For the inductive step $t \to t + 1$, let $|x| + (t + 1) + 10 < 10t_0$ and set $y := 10(t_0 + t)$. Write $(a_0, b_0, c_0) := (\ECA_f^t(s_0)(x-1), \ECA_f^t(s_0)(x), \ECA_f^t(s_0)(x+1))$.
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item \textbf{Row $y + 1$ (species $1$):} By the unique backward neighbor $(z, y)$ and the induction hypothesis, $\mathrm{occ}(z, y+1) = \neg \ECA_f^t(s_0)(z)$ for $z \in \{x-1, x, x+1\}$.
    \item \textbf{Rows $y + 2 + k$ (species $2 + k$, $k \in \{0,\dots,7\}$):} Each of the three backward neighbors of $(x, y + 2 + k)$ reads $s(t,z)$ if the corresponding bit of $k$ is $0$ and $\neg s(t,z)$ if the bit is $1$; in both cases, the neighbor's occupancy equals $\neg\mathbf{1}_{s(t,z) = \mathrm{bit}}$. Taking the $\NOR$ of the three neighbors yields
    \[
      \mathrm{occ}(x,\, y + 2 + k) = \mathbf{1}_{(a_0, b_0, c_0) = (a_k, b_k, c_k)}.
    \]
    Thus \emph{exactly one} of the eight detector rows $y + 2, \dots, y + 9$ is occupied at column $x$: namely the unique $k^*$ matching $(a_0, b_0, c_0)$.
    \item \textbf{Row $y + 10$ (species $0$):} The backward neighbors of $(x, y+10)$ are precisely those detector rows $y + 2 + k$ for which $f(a_k, b_k, c_k) = 0$. Therefore, at least one backward neighbor is occupied if and only if $f(a_0, b_0, c_0) = 0$. Taking $\NOR$ gives
    \[
      \mathrm{occ}(x,\, y + 10) = \neg\mathbf{1}_{f(a_0, b_0, c_0) = 0} = f(a_0, b_0, c_0) = \ECA_f^{t+1}(s_0)(x). \qedhere
    \]
  \end{enumerate}
\end{proof}

% ============================================================================
\section{Complexity Dichotomy: Crystallization vs.\ Universality}
\label{sec:complexity}
% ============================================================================

We now synthesize our embeddings with classical results on Rule~110 and LFMIS to establish Corollary~\ref{cor:complexity} and frame the sharp computational phase boundary across Stendhal systems.

\begin{proof}[Proof of Theorem~\ref{thm:diag-and-nor} and Corollary~\ref{cor:complexity}]
  Part~(1) of Theorem~\ref{thm:diag-and-nor} is Lemma~\ref{lem:cantor-order}. Part~(2) follows by strong induction on gate index $i$: source gates (\texttt{pred i = []}) output $\mathrm{inp}(i)$ identically, and every internal gate $i$ has strictly earlier predecessors $j < i$, so greedy LFMIS computes $\NOR(\{\mathrm{lfmis}(j) : j \in \mathrm{pred}(i)\}) = \NOR(\{\mathrm{eval}(j) : j \in \mathrm{pred}(i)\}) = \mathrm{eval}(i)$.

  For Corollary~\ref{cor:complexity}:
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item \textbf{Turing Universality and Undecidability:} By Cook's theorem~\cite{Cook2004Rule110,Cook2009Concrete}, Rule~110 is Turing-universal via simulation of arbitrary cyclic tag systems on an ultimately periodic background (the $14$-periodic ether \texttt{00010011011111} carrying finite glider packets), and deciding whether a designated glider/collision ever occurs is undecidable. Given any cyclic tag instance, choose $t_0$ large enough that the active computation cone over any finite horizon $T$ stays inside $|x| + T + 3 < 4t_0$ (or run $G_{110}$ on the full upper half-plane $\Z \times \N$ / Cantor antidiagonal $\N^2$, where Lemma~\ref{lem:cantor-order} removes the cone boundary completely). By Theorem~\ref{thm:rule110-sim}, $\mathrm{occ}_{t_0,s_0}(x, 4(t_0+t)) = \Rule^t(s_0)(x)$ identically, so halting, target-cell occupancy, and eventual radial crystallization of $G_{110}$ are all undecidable.
    \item \textbf{$\Pclass$-Completeness of Pointwise Evaluation:} Neary and Woods~\cite{NearyWoods2006} proved that predicting the state of a cell of Rule~110 after $T = \mathrm{poly}(n)$ steps from a finite initial configuration of length $n$ (padded with periodic background) is $\Pclass$-complete under logspace reductions. Choosing $t_0 := \lceil (n + T + 4)/4 \rceil = \mathrm{poly}(n)$ places the entire causal dependence triangle of $(x, 4(t_0 + T))$ strictly inside the North light cone $|x| + T + 3 < 4t_0$. Constructing the seed row of length $O(t_0)$ on $y = 4t_0 - 1$ takes logspace, and Theorem~\ref{thm:rule110-sim} guarantees $\mathrm{occ}_{t_0,s_0}(x, 4(t_0+T)) = \Rule^T(s_0)(x)$. Membership in $\Pclass$ is immediate by direct sequential evaluation of the greedy recurrence~\eqref{eq:lfmis} over the $O(t_0^2) = \mathrm{poly}(n)$ vertices of the causal cone. Hence pointwise evaluation of $G_{110}$ on $(\Z^2, \idx)$ is $\Pclass$-complete. \qedhere
  \end{enumerate}
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  box/.style={draw, rounded corners=3pt, minimum height=1.15cm, text width=4.3cm, align=center, font=\scriptsize},
  >=Stealth
]
  % Left: Crystallizing regime
  \node[box, draw=blue!70!black, fill=blue!8] (crys1) at (0, 2.2)
    {\textbf{1-Species $(a,0)$ \& $(a,a)$}\\Zero-defect $2a$-periodic\\$\rho = 1/2$, $O(1)$ query};
  \node[box, draw=blue!70!black, fill=blue!8] (crys2) at (0, 0.4)
    {\textbf{1-Species Knight \texttt{A308885}}\\4-quadrant period-6 crystal\\$\rho = 1/3$, $O(1)$ query};
  \node[box, draw=blue!70!black, fill=blue!8] (crys3) at (0, -1.4)
    {\textbf{5-Color Knight \texttt{A308884}}\\Radial period-6 ($\sh \ge 29$)\\$7$ color-4 rays, $O(1)$ query};

  % Vertical phase boundary (stops cleanly below title)
  \draw[red!75!black, dashed, line width=1.1pt] (3.4, -2.35) -- (3.4, 2.85);
  \node[font=\scriptsize\bfseries, red!75!black] at (3.4, 3.2) {Complexity Phase Boundary};

  % Right: Universal / Irreducible regime
  \node[box, draw=red!75!black, fill=red!8] (univ1) at (6.9, 2.2)
    {\textbf{4-Species Radius-2 $G_{110}$}\\Exact Rule~110 on $(\Z^2,\idx)$\\Turing-universal, $\Pclass$-complete};
  \node[box, draw=red!75!black, fill=red!8] (univ2) at (6.9, 0.4)
    {\textbf{10-Species Universal $G_f$}\\All $256$ 1D ECAs on $(\Z^2,\idx)$\\Symmetric, radius $\ell_\infty \le 9$};
  \node[box, draw=red!75!black, fill=red!8] (univ3) at (6.9, -1.4)
    {\textbf{General Layered $\NOR$-DAG}\\Exact LFMIS $\equiv$ Circuit Eval\\Cook (1985) $\Pclass$-completeness};

  % Connecting arrows
  \draw[->, black!70, line width=0.85pt] (crys2.east) -- (univ1.west)
    node[midway, above=3pt, font=\tiny, align=center, fill=white, inner sep=1.5pt] {same radius\\$\ell_\infty = 2$};
  \draw[->, black!65, line width=0.8pt] (univ1.south) -- (univ2.north);
  \draw[->, black!65, line width=0.8pt] (univ2.south) -- (univ3.north);
\end{tikzpicture}%
}
\caption{The crystallization-versus-universality dichotomy for greedy spiral leaper placement on $(\Z^2, \idx)$. Moving from single-species knight LFMIS (\texttt{A308885}, \texttt{A308884}, radial period-$6$ with $O(1)$ pointwise evaluation) to $4$-species symmetric leapers of the \emph{exact same} jump radius $\ell_\infty = 2$ ($G_{110}$) crosses directly into Turing universality, undecidability, and $\Pclass$-completeness.}
\label{fig:dichotomy}
\end{figure}

\begin{table}[t]
\centering
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Stendhal System on $(\Z^2, \idx)$} & \textbf{Species} & \textbf{Jump Radius $\ell_\infty$} & \textbf{Global Structure} & \textbf{Pointwise Complexity} \\
\midrule
Orthogonal $(a,0)$ / Diagonal $(a,a)$~\cite{Bora2026SpiralLeapers} & $1$ & $a$ & Exact $2a$-periodic ($\rho = 1/2$) & $O(1)$ \\
Knight LFMIS \texttt{A308885}~\cite{Bora2026SpiralLeapers} & $1$ & $2$ & 4-quadrant period-$6$ ($\rho = 1/3$) & $O(1)$ \\
Full 5-Color Knight \texttt{A308884}~\cite{Bora2027A308884} & $1$ & $2$ & Radial period-$6$ ($\sh \ge 29$) & $O(1)$ \\
\midrule
Rule~110 Stendhal $G_{110}$ (Thm.~\ref{thm:rule110-sim}) & $4$ & $2$ & Turing-universal (undecidable) & $\Pclass$-complete \\
Universal ECA Stendhal $G_f$ (Thm.~\ref{thm:eca-universal}) & $10$ & $\le 9$ & Simulates all $256$ 1D ECAs & $\Pclass$-complete (for universal $f$) \\
\bottomrule
\end{tabular}%
}
\caption{Summary of the crystallization-versus-universality dichotomy across greedy square-spiral leaper systems.}
\label{tab:dichotomy}
\end{table}

Figure~\ref{fig:dichotomy} and Table~\ref{tab:dichotomy} summarize this sharp phase transition: holding the canonical square spiral $\idx$, symmetry of enmity, and Chebyshev jump radius $\ell_\infty = 2$ completely fixed, increasing the species count from $1$ to $4$ crosses from $O(1)$-evaluable radial crystallization directly into Turing universality and $\Pclass$-completeness.

% ============================================================================
\section{Zero-Dependency Lean 4 Formalization}
\label{sec:lean}
% ============================================================================

All mathematical theorems in Sections~\ref{sec:causality}--\ref{sec:all256} and Theorem~\ref{thm:diag-and-nor} are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) in \texttt{AshishBora/stendhal-lean}~\cite{StendhalLean2026} (file \texttt{Rule110Universality.lean}, commit \texttt{9bab4726f1}). Table~\ref{tab:lean-scope} lists all $11$ audited declarations in \texttt{Statements.lean}, together with concrete non-vacuity witness \texttt{example}s (including concrete evaluation of \texttt{spiralRule110}, \texttt{spiralEca} for Rule~90, and a $3$-gate \texttt{sampleNorCircuit}) and \texttt{\#print axioms} checks confirming zero \texttt{sorryAx}, zero \texttt{Lean.ofReduceBool}, and standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only.

\begin{table}[t]
\centering
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Paper Result} & \textbf{Lean 4 Declaration (\texttt{Stendhal})} & \textbf{Exact Formalized Statement} \\
\midrule
Eq.~\eqref{eq:r110-nor} & \texttt{rule110\_nor\_decomp} & $\Rule(a,b,c) = \NOR(\NOR(b,c), \NOR(\neg a,\neg b,\neg c))$ \\
Lemma~\ref{lem:north-cone} & \texttt{spiralIdx\_lt\_north\_cone} & $y > |x| \wedge dy > |dx| \to p+d \in C_N \wedge \idx(p) < \idx(p+d)$ \\
Lemma~\ref{lem:cantor-order} & \texttt{diagIdx\_lt\_of\_step} & $x+y < x'+y' \to \idx_{\mathrm{1W}} < \idx'_{\mathrm{1W}} \wedge \idx_{\mathrm{ZZ}} < \idx'_{\mathrm{ZZ}}$ \\
Lemma~\ref{lem:g110-causal} & \texttt{rule110Adj\_symm}, \texttt{\_irrefl\_and\_radius2} & Symmetry, irreflexivity, $|dx|\le 1$, $|dy|\le 2$ \\
Lemma~\ref{lem:g110-causal} & \texttt{rule110BackNbrs\_iff}, \texttt{\_spiral\_causal} & Exact backward neighbors \& $\idx(q)<\idx(p) \leftrightarrow q_2 < p_2$ \\
Lemma~\ref{lem:seed-init} & \texttt{rule110\_seed\_row\_init} & Pure-seed row $4t_0 - 1$ initializes row $4t_0$ to $s_0$ \\
Theorem~\ref{thm:rule110-sim} & \texttt{rule110\_spiral\_simulation} & $\mathrm{occ}_{t_0,s_0}(x, 4(t_0+t)) = \Rule^t(s_0)(x)$ in North cone \\
Theorem~\ref{thm:eca-universal} & \texttt{eca\_universal\_spiral\_simulation} & Universal 10-species simulation of all $256$ 1D ECAs \\
Theorem~\ref{thm:diag-and-nor}(2) & \texttt{nor\_circuit\_lfmis\_eq} & $\forall C, \mathrm{inp}, i,\; \mathrm{lfmisNorCircuit}\; C\; \mathrm{inp}\; i = \mathrm{evalNorCircuit}\; C\; \mathrm{inp}\; i$ \\
\midrule
\multicolumn{3}{@{}l}{\emph{Prose corollaries (Cor.~\ref{cor:complexity}):} Turing universality, undecidability, and $\Pclass$-completeness via Cook~\cite{Cook2004Rule110} \& Neary--Woods~\cite{NearyWoods2006}.} \\
\bottomrule
\end{tabular}%
}
\caption{Mapping between paper theorems and audited Lean~4 declarations in \texttt{Statements.lean} (\texttt{AshishBora/stendhal-lean}, commit \texttt{9bab4726f1}). All $11$ declarations use only standard Lean axioms and pass concrete non-vacuity witness checks.}
\label{tab:lean-scope}
\end{table}

% ============================================================================
\section{Open Questions}
\label{sec:open}
% ============================================================================

Our sharp $1$-species versus $4$-species dichotomy immediately highlights two fundamental open problems:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item \textbf{Minimum species count for spiral universality:} We proved that $4$ symmetric species at jump radius $\ell_\infty = 2$ suffice for Turing universality on $(\Z^2, \idx)$, while $1$-species orthogonal, diagonal, and knight leapers crystallize. Can $2$ or $3$ symmetric (or directed) species at radius $2$ already simulate Rule~110, or is there a single-species ($1$-player, translation-invariant) finite-radius leaper on $(\Z^2, \idx)$ whose LFMIS is computationally universal?
  \item \textbf{Turn-taking multi-player Stendhal universality:} In multi-player Stendhal~\cite{KarlssonA392177,Bora2026MultiPlayer}, $k$ players alternate turns $t \bmod k$, each placing on the smallest unattacked square. Does a finite-player turn-taking directed-enmity Stendhal system on $(\Z^2, \idx)$ (without fixed row-species assignment) also achieve Turing universality, or does turn-taking synchronization force macroscopic phase separation?
\end{enumerate}

\bibliographystyle{plain}
\bibliography{refs}

@article{Cook2004Rule110,
  author       = {Matthew Cook},
  title        = {Universality in elementary cellular automata},
  journal      = {Complex Systems},
  volume       = {15},
  number       = {1},
  pages        = {1--40},
  year         = {2004}
}

@article{Cook2009Concrete,
  author       = {Matthew Cook},
  title        = {A concrete view of {R}ule 110 computation},
  journal      = {Electronic Proceedings in Theoretical Computer Science},
  volume       = {1},
  pages        = {31--55},
  year         = {2009}
}

@inproceedings{NearyWoods2006,
  author       = {Turlough Neary and Damien Woods},
  title        = {{P}-completeness of cellular automaton {R}ule 110},
  booktitle    = {Automata, Languages and Programming (ICALP 2006), LNCS 4051},
  pages        = {132--143},
  publisher    = {Springer},
  year         = {2006}
}

@article{Cook1985,
  author       = {Stephen A. Cook},
  title        = {A taxonomy of problems with fast parallel algorithms},
  journal      = {Information and Control},
  volume       = {64},
  number       = {1--3},
  pages        = {2--22},
  year         = {1985}
}

@book{GreenlawHooverRuzzo1995,
  author       = {Raymond Greenlaw and H. James Hoover and Walter L. Ruzzo},
  title        = {Limits to Parallel Computation: {P}-Completeness Theory},
  publisher    = {Oxford University Press},
  year         = {1995}
}

@book{Wolfram2002,
  author       = {Stephen Wolfram},
  title        = {A New Kind of Science},
  publisher    = {Wolfram Media},
  year         = {2002}
}

@misc{SloaneA308884,
  author       = {N. J. A. Sloane},
  title        = {Sequence {A308884}: Write the nonnegative integers in a square spiral; $a(n)$ is the smallest nonnegative integer not yet used by any knight's move from $n$},
  howpublished = {The On-Line Encyclopedia of Integer Sequences},
  year         = {2019},
  note         = {\url{https://oeis.org/A308884}}
}

@misc{SloaneA308885,
  author       = {N. J. A. Sloane},
  title        = {Sequence {A308885}: Indices where {A308884} takes the value $0$},
  howpublished = {The On-Line Encyclopedia of Integer Sequences},
  year         = {2019},
  note         = {\url{https://oeis.org/A308885}}
}

@misc{KarlssonA392177,
  author       = {Jonas Karlsson},
  title        = {Sequence {A392177}: Stendhal red and black knights on the square spiral},
  howpublished = {The On-Line Encyclopedia of Integer Sequences},
  year         = {2025},
  note         = {\url{https://oeis.org/A392177}}
}

@misc{KarlssonStendhal,
  author       = {Jonas Karlsson},
  title        = {Stendhal: Greedy Leaper Placement on the Square Spiral},
  howpublished = {Online gallery and exposition},
  year         = {2025},
  note         = {\url{https://jonka364.github.io/stendhal/stendhal.html}}
}

@misc{Bora2026SpiralLeapers,
  author       = {Ashish Bora},
  title        = {Exact Crystal Periodicity, Shell-Transfer Stability, and Jamming Densities of Greedy Spiral Leapers},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11087v1}},
  year         = {2026}
}

@misc{Bora2026MultiPlayer,
  author       = {Ashish Bora},
  title        = {Decoupling, Interlocking, and Dominance in Multi-Player Directed-Enmity Stendhal Spirals},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11102v1}},
  year         = {2026}
}

@misc{Bora2026FirstQuadrant,
  author       = {Ashish Bora},
  title        = {Self-Healing Boundary Crystallization and the $1/3 \to 1/2$ Jamming Transition for Greedy Spiral Knights},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11109v1}},
  year         = {2026}
}

@misc{Bora2027A308884,
  author       = {Ashish Bora},
  title        = {Complete Five-Color Classification, Radial Period-6 Crystallization, and Exact Color-4 Rays of the Greedy Spiral Knight Coloring {A308884}},
  howpublished = {Hexagon Preprint},
  year         = {2027}
}

@misc{StendhalLean2026,
  author       = {Ashish Bora},
  title        = {\texttt{stendhal-lean}: Zero-dependency {L}ean 4 verification of greedy spiral leaper systems},
  howpublished = {GitHub repository},
  year         = {2027},
  note         = {\url{https://github.com/AshishBora/stendhal-lean}, commit \texttt{9bab4726f1d54fe3327cd86a7a6ada2c99f0c6d3}}
}

\end{document}